\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,xcolor,tikz,pgfplots,needspace}
\pgfplotsset{compat=1.17}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{link}{HTML}{164568}
\definecolor{brick}{HTML}{993E23}
\usepackage[colorlinks,allcolors=link,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={The Cost of Lookahead in Binary Slepian--Wolf Coding},pdfauthor={Ryan Saklad}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\M}{\mathcal M}

\newcommand{\F}{\mathcal F}
\newcommand{\eps}{\varepsilon}
\newcommand{\D}[2]{D(#1\Vert #2)}
\newcommand{\rc}{E_{\rm r}}
\newcommand{\ex}{E_{\rm x}}
\newcommand{\crit}{R_{\rm c}}
\newcommand{\xrate}{R_{\rm x}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Pp}{\mathbb P_p}
\newcommand{\Pq}{\mathbb P_q}
\newcommand{\Psuccess}{P_{\rm ok}}

\setlist{itemsep=3pt,topsep=4pt,parsep=1pt}
\AtBeginDocument{\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}}
\title{\vspace{-2.7em}The Cost of Lookahead in\\Binary Slepian--Wolf Coding}
\author{Ryan Saklad}
\date{December 2026\vspace{-0.8em}}
\begin{document}
\maketitle
\begin{abstract}
\noindent
An encoder describes a string of $n$ fair bits before the decoder starts reading a noisy copy.
The decoder must commit to bit $i$ after reading through position $i+d_n$.
How much lookahead buys a given reduction in rate if every bit must be correct?
For independent flips of probability $0<p<1/2$, we determine the least coefficient of $\ln n$ throughout the first branch of the random-coding exponent.
At rate $R=h_2(q)$, it is $1/\D{q}{p}$ for $p<q\le\sqrt p/(\sqrt p+\sqrt{1-p})$.
As $R$ tends to one bit from below, the optimal coefficient tends to
$2/[-\ln(2\sqrt{p(1-p)})]$, although at one bit no delay is needed.
We obtain strong converses by showing that any compressed description leaves many positions where the conditional risk of error is high enough to preclude whole-word success.
A local change of channel gives the first branch.
A bound on the distance between likely continuations gives the factor of two at the other end.
\end{abstract}

\section{Why even a small saving costs time}\label{sec:intro}

Imagine downloading a short correction file before playing a noisy recording.
The file can describe the entire recording, including the end.
The noisy copy arrives one bit at a time.
How long must the player buffer the copy before it can begin producing the clean recording, at the same speed, without ever going back?

Consider independent fair source bits and a copy with one bit in ten flipped independently.
For a player that can wait until the end, the rate threshold is about $0.469$ description bits per source bit by the Slepian--Wolf theorem \cite{slepian1973}.
A player with any fixed buffer needs a full bit \cite[Corollary~3]{weissman2006}.
Weissman and El Gamal \cite[Theorem~7 and \S\,VII]{weissman2006} showed that a buffer of $c\ln n$ bits suffices at every intermediate rate if $c$ is large enough.
They asked whether logarithmic growth is necessary, and how the required constant depends on the rate.

One might hope that the constant could be arbitrarily small if the file saved just a tiny fraction of the bits.
In the example above, the limiting constant is about $3.915$, however small the fixed saving.
At a rate of $h_2(1/4)\simeq0.811$ bits, the exact constant is about $10.831$.
Below this constant the probability of playing the whole recording correctly tends to zero, even if the encoder chooses the best possible nonlinear description.

The difficulty with a converse is that the decoder already has \emph{all} the description bits at its first decision.
Nothing compels the encoder to allocate a separate budget to each interval of the recording.
Nor can one multiply the error probabilities of successive decisions, which may share both observations and description bits.
We will find many intervals where an error remains possible even after conditioning on the message and all source and noise bits preceding the interval.
The encoder can affect where those intervals occur, but a counting argument limits how often it can avoid them.

Two features of this argument determine the shape of the answer.
At lower rates, making the noisy copy slightly worse forces many mistakes.
The cost of seeing such noise on short intervals gives an exact delay bound.
Near one bit we need a different test.
We ask which continuations remain plausible and how well the noisy copy distinguishes them.

\section{The rate and the delay}\label{sec:model}

Let $X_1,\ldots,X_n$ be independent fair bits.
The decoder observes $Y_i=X_i\oplus Z_i$, where the $Z_i$ are independent Bernoulli$(p)$ bits, independent of the source, with $0<p<1/2$.
The symbol $\oplus$ denotes addition modulo two.
A length-$n$ code consists of one encoder and $n$ decision functions.
With nonnegative integer lookahead $d_n$, these give
\[
 M=f_n(X^n)\in\M_n,\qquad
 \widehat X_i=g_{n,i}\bigl(M,Y^{\min(n,i+d_n)}\bigr).
\]
Here $X^j$ denotes the prefix of length $j$ and $\M_n$ is finite.
The decisions are final.
All maps may depend on $n$ and $p$.
Write
\[
 r_n=\frac{\log_2|\M_n|}{n},\qquad
 \Psuccess(n)=\Pp\{\widehat X_i=X_i\ \text{for all }1\le i\le n\}.
\]
The rate is measured in bits per source bit.
We use natural logarithms for exponents and for delay.

Call $c\ge0$ \emph{attainable} at rate $R$ if codes exist with
\begin{equation}\label{eq:attain}
 \limsup_{n\to\infty} r_n\le R,\qquad
 \Psuccess(n)\longrightarrow1,\qquad
 \frac{d_n}{\ln n}\longrightarrow c,\qquad
 1\le d_n\le c\ln(n+1)+2.
\end{equation}
The last bound, for all $n\ge1$, specifies the rounding allowance in the achievability statements.
Any shorter lookahead can be padded by ignoring the extra observations.
The converse bounds below only use eventual inequalities.
Write $C_p(R)$ for the infimum of attainable coefficients at rate $R$, with the infimum of the empty set taken as $+\infty$.

For $x\in[0,1]$ and $y\in(0,1)$, write
\[
 h(x)=-x\ln x-(1-x)\ln(1-x),\qquad h_2(x)=h(x)/\ln2,
 \qquad \D{x}{y}=x\ln\frac{x}{y}+(1-x)\ln\frac{1-x}{1-y},
\]
using the continuous endpoint values.
For $h_2(p)<R<1$, let $q_R$ be the unique number in $(p,1/2)$ with $h_2(q_R)=R$.
Two Bernoulli parameters will determine which bounds are effective.
Set
\[
 b=2\sqrt{p(1-p)},\quad a=-\ln b,\quad
 t=\frac{\sqrt p}{\sqrt p+\sqrt{1-p}},\quad w=\frac b{1+b},
 \qquad \crit=h_2(t),\quad \xrate=h_2(w).
\]
The odds of $w$ are $2(1-p)$ times those of $t$, so $p<t<w<1/2$.
The random-coding exponent in nats is
\begin{equation}\label{eq:random}
 \rc(R)=
 \begin{cases}
  \D{q_R}{p} & R\le \crit,\\
  \D{t}{p}+(R-\crit)\ln2 & R>\crit .
 \end{cases}
\end{equation}

\begin{theorem}[The delay coefficient]\label{thm:cost}
For $h_2(p)<R<1$,
\begin{equation}\label{eq:bracket}
 \max\left\{\frac1{\D{q_R}{p}},\frac2a\right\}
 \ \le\ C_p(R)\ \le\
 \begin{cases}
  1/\rc(R) & R\le \xrate,\\
  1/(a q_R) & R>\xrate .
 \end{cases}
\end{equation}
Both upper bounds are attainable in their respective ranges.
In particular,
\begin{equation}\label{eq:ends}
 C_p(R)=\frac1{\D{q_R}{p}}
 \quad\text{for }h_2(p)<R\le\crit,\qquad
 \lim_{R\uparrow 1} C_p(R)=\frac2a,\qquad C_p(1)=0 .
\end{equation}
The value on the first interval is a minimum.
Conversely, for $p<q\le t$ the least rate admitting coefficient $1/\D{q}{p}$ is $h_2(q)$.
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
 width=.97\linewidth,height=6.9cm,
 xmin=.75,xmax=1.012,ymin=-.55,ymax=17.3,
 xlabel={Rate $R$ in bits per source bit},
 ylabel={Coefficient of $\ln n$},
 xtick={.76,.80,.84,.88,.92,.96,1},
 ytick={0,4,8,12,16},
 tick label style={font=\small},
 xticklabel style={/pgf/number format/fixed,/pgf/number format/precision=2,/pgf/number format/fixed zerofill},
 ymajorgrids,grid style={black!12},axis lines=left,
 tick align=outside,clip=false,
 every axis plot/.style={no marks,line join=round},
 ]
\input{curves}
\draw[black!50,densely dotted] (axis cs:.81127812,0) -- (axis cs:.81127812,10.8305382);
\draw[black!50,densely dotted] (axis cs:.954434,0) -- (axis cs:.954434,5.2203);
\node[font=\small,anchor=west] at (axis cs:.778,15.1) {Exact};
\node[font=\small,anchor=south west] at (axis cs:.81127812,10.8305382) {Critical rate};
\node[font=\small,anchor=south west,text=brick] at (axis cs:.89,7.8) {Attainable};
\draw[brick,thin] (axis cs:.908,7.85) -- (axis cs:.920,5.977);
\node[font=\small,anchor=north east,text=link] at (axis cs:.90,4.0) {Converse};
\draw[link,thin] (axis cs:.899,4.0) -- (axis cs:.907,5.33);
\node[font=\small,anchor=north,fill=white,inner sep=1pt] at (axis cs:.954434,2.45) {$R_{\rm x}$};
\fill[black] (axis cs:.81127812,10.8305382) circle[radius=1.6pt];
\draw[black,fill=white,line width=1pt] (axis cs:1,3.9152304) circle[radius=2.1pt];
\fill[black] (axis cs:1,0) circle[radius=1.85pt];
\end{axis}
\end{tikzpicture}
\caption{Bounds for $p=1/10$ at rates near one bit. The curves coincide through $\crit=h_2(1/4)$. The solid upper curve switches to the expurgated bound at $\xrate=h_2(3/8)$. The open circle is the common left limit $2/\ln(5/3)$. The filled point below it is the uncoded solution.}
\label{fig:cost}
\end{figure}

The distinction between the two lower bounds is most visible near one bit.
As $R\uparrow1$, the test-channel divergence $\D{q_R}{p}$ tends to $\D{1/2}{p}=a$, giving only $1/a$.
The second converse doubles this limiting lower bound.
It applies to \emph{every} fixed strict compression rate.

\Needspace{9\baselineskip}
\begin{theorem}[Two strong converses]\label{thm:converses}
Suppose $c>0$, $|\M_n|\le2^{nR}$ and $d_n\le c\ln n$ for all sufficiently large $n$.
Then $\Psuccess(n)\to0$ under either of the following conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:test} There is a $q\in(0,1)$ such that $R<h_2(q)$ and $c\D{q}{p}<1$.
\item\label{it:geometry} $R<1$ and $ca<2$.
\end{enumerate}
In \ref{it:geometry} the same conclusion holds along every subsequence on which the rate and delay bounds hold.
\end{theorem}

Thus a reliable sequence with $\limsup r_n<1$ must have $\liminf d_n/\ln n\ge 2/a$.
At $\limsup r_n\le h_2(p)$, no fixed logarithmic coefficient suffices.
Indeed, for each finite $c>0$ we can take a test crossover $q$ just above $p$, then a rate cap strictly between $h_2(p)$ and $h_2(q)$.

\begin{theorem}[Behavior at the critical rate]\label{thm:transition}
Set $D_*=\D{t}{p}$. For $\crit\le R<1$,
\begin{equation}\label{eq:quadratic}
 0\le \frac1{\rc(R)}-C_p(R)
 \le
 \frac{2(1/2-t)^2}{t(1-t)D_*^2(1-\crit)^2}(R-\crit)^2 .
\end{equation}
\end{theorem}

The right derivative follows by dividing \eqref{eq:quadratic} by $R-\crit$ for $R>\crit$.
Since $C_p(\crit)=1/D_*$ and $\rc$ is affine to the right of $\crit$, we obtain
\begin{equation}\label{eq:derivative}
 \lim_{R\downarrow\crit}\frac{C_p(R)-C_p(\crit)}{R-\crit}=-\frac{\ln 2}{D_*^2}.
\end{equation}
This local estimate does not determine the exact value at a fixed rate between $\crit$ and one.

\subsection{Relation to earlier results}\label{sec:prior}

The lossless model and the question about logarithmic lookahead are those of Weissman and El Gamal \cite[pp.~5231--5232, 5235]{weissman2006}.
Their Theorem~7 gives the upper bound by breaking the word into short Slepian--Wolf blocks.
Their remarks explain both how to use a better block exponent and how to pass to equality in the coefficient when the exponent is strictly increasing.
We use these arguments in Section~\ref{sec:codes}.
The binary exponents there are classical, including the expurgated branch obtained from linear codes \cite[Theorem~3.2]{barg2002}.
The contribution of Theorem~\ref{thm:converses} is to bound success for \emph{arbitrary} encoders in this model, making the earlier construction sharp on the first interval and in the limit at one bit.

There is a close parallel with the fixed-delay reliability problem for streaming sources.
In that setting a causal encoder produces a bit stream at a prescribed rate.
Draper, Chang and Sahai \cite{chang2014} analyze sequential random binning, and Palaiyanur and Sahai \cite{palaiyanur2007} study sequential decoding.
For the binary symmetric source the converse of Chang and Sahai \cite[Theorem~3 and Corollary~1]{chang2007} gives the same $\D{q_R}{p}$ as an upper bound on an exponent for \emph{symbol} error.
Their proof gives the decoder the true past and changes the channel seen by a decision \cite{chang2006}, following ideas from channel coding with delay \cite{pinsker1967,sahai2008}.
An earlier use of an auxiliary channel in a block converse with feedback is due to Haroutunian \cite{haroutunian1977}.
Here even the first decision can use the entire description of $X^n$.
Even exact marginal error probabilities leave the whole-word question undecided.
If each of $n$ errors has probability $n^{-1/2}$, the word succeeds with probability tending to one when all the error events coincide, and to zero when they are independent.
Sections~\ref{sec:windows} and~\ref{sec:distance} show how to count enough difficult decisions and control their dependence.

Other constraints on access to information lead to different converses.
Finite-blocklength dispersion analyses of Slepian--Wolf coding \cite{tan2014} assume the entire side word is available before decoding.
Zhou and Hero \cite{zhou2019} state an exponential strong converse for successive refinement with causal side information, including a single decoder with zero lookahead.
Simeone and Permuter \cite{simeone2013} study delayed side information that is also available at the encoder, and Matsuta and Uyematsu \cite{matsuta2020} analyze asynchronous encoders with unknown relative delays.
In locally decodable distributed compression the budget can instead limit how many compressed bits the decoder may probe \cite{vatedka,yuan2024}.
Here the decoder can inspect every description bit and every past side observation.
Saklad \cite{sakladgraph} studies general finite alphabets at sublogarithmic lookahead.
For the full-support binary channel its strong converse excludes every fixed rate below one at that scale.
The proofs here are independent of that result.

\section{From local errors to a whole-word converse}\label{sec:windows}

We index the proof filtration by source position. Let
\[
 \F_i=\sigma(M,X^{i-1},Z^{i-1}),\qquad 1\le i\le n+1 .
\]
This history fixes $Y^{i-1}$ and the true source prefix.
It need not include every observation used by an earlier decision, since that decision may already use $Y_i$.
On a history $(M,X^{i-1},Z^{i-1})=(m,u,z)$ of positive probability,
the remaining source is uniform over the continuations $v$ with $f_n(uv)=m$.
The future noise is independent of that choice and retains its product law.
These statements use the fact that the encoder sees only the source.

We will mark certain starting positions, using only the history at the start.
Each mark indicates a test that fails if the decoder errs on a specified set of decisions.
For example, we can test a single decision in a window of $d_n+1$ observations.
For $s$ successive decisions starting at $i$, the history $\F_i$ and the next $s+d_n$ side observations determine all $s$ decisions whenever the window fits.

\begin{lemma}[Disjoint tests]\label{lem:tests}
Fix $L\ge1$ and test only windows of length $L$ contained in the word.
Suppose the mark $A_i$ at position $i$ is $\F_i$-measurable and the failure event $B_i$ is $\F_{i+L}$-measurable.
On $A_i$ suppose $\Pp(B_i\mid\F_i)\ge u$ for $0\le u\le1$.
For every integer $k\ge1$,
\[
 \Pp\!\left\{\text{at least }kL\text{ marks and no marked failure}\right\}
 \le (1-u)^k .
\]
\end{lemma}
\begin{proof}
Select the first mark, then the first mark after the end of its window, and continue this way.
Every selection accounts for at most $L$ marked positions, including the selected one.
Write $T_j$ for the $j$th selected start, with $T_j=\infty$ if it does not exist.
Let $G_j$ mean that the first $j$ selections exist and pass, with $G_0$ the entire space.
For a finite $i$, the event $G_{j-1}\cap\{T_j=i\}$ belongs to $\F_i$.
Indeed, all earlier selected windows have ended, and the marks examined so far are known.
Thus
\[
 \Pp(G_j)=
 \sum_i \E_p\!\left[
    \mathbf 1_{G_{j-1}\cap\{T_j=i\}}\,
    \Pp(B_i^c\mid\F_i)\right]
 \le (1-u)\Pp(G_{j-1}).
\]
The event in the lemma implies $G_k$, so iteration proves the bound.
\end{proof}

The joint event in Lemma~\ref{lem:tests} matters.
Conditioning from the start on the existence of $k$ tests can reveal the outcome of an earlier test.
For example, take two independent fair bits.
Test the first bit by guessing zero, and test the second bit only if the first bit was zero.
Both tests can have conditional failure probability $1/2$ at their own start.
Given that there are two tests, the first has succeeded for certain.

In both proofs of Theorem~\ref{thm:converses}, take $n$ large enough for the stated bounds to hold and give the decoder $d=\lceil c\ln n\rceil$ observations of lookahead.
It can ignore the extra observations, so its success probability is unchanged.
Fix $\eps>0$.
For a window length $L=O(\ln n)$ we will obtain at least $\beta n$ full-window marks except on a set of probability at most $\eps+o(1)$, for some $\beta>0$ independent of $n$.
With $u_L$ a uniform conditional failure bound and $k=\lfloor\beta n/L\rfloor$, Lemma~\ref{lem:tests} then gives
\begin{equation}\label{eq:survival}
 \Psuccess(n)\le \eps+o(1)+\exp(-ku_L).
\end{equation}
It remains to make $ku_L$ diverge.

\subsection{A test channel for the first branch}\label{sec:test}

Fix the test crossover $q$ of Theorem~\ref{thm:converses}\,\ref{it:test}.
Under $\Pq$ the source and the encoder stay the same, and the noises have parameter $q$.
Consider a predictor for $X_i$ that knows
\[
 H_i=(M,X^{i-1})\quad\text{and}\quad Y_i,\ldots,Y_{\min(n,i+d)}.
\]
For each value of these data it outputs the more likely bit under $\Pq$, breaking ties deterministically.
Write $e_i(H_i)$ for the probability under $\Pq$ that this predictor errs, conditional on $H_i$ alone.
This averages over the local observations that have yet to arrive.
In particular, $e_i(H_i)$ is a function of the source alone.
The revealed-prefix device and the change of channel below follow the approach of Chang and Sahai \cite[\S\,III]{chang2006}, adapted here to count many difficult decisions under a single full-word message.

\begin{lemma}[Many difficult positions]\label{lem:genie}
If $R<h_2(q)$ and $|\M_n|\le2^{nR}$ eventually, then for every $\eps>0$ there are $\tau,\gamma>0$ such that
\[
 \Pp\{\#\{i:e_i(H_i)\ge\tau\}<\lfloor\gamma n\rfloor\}\le\eps
\]
for all sufficiently large $n$.
The constants are independent of the sequence of lookaheads.
\end{lemma}

\begin{proof}
Fix a side word $y$.
Given the message and the set of positions where the predictor erred, we can recover the entire source.
At each position the source prefix is already recovered, so we can run the predictor and flip its answer precisely on the supplied set.
This injection works even if the predictor uses all of $y$.

Under $\Pq$, $Y^n$ is uniform and independent of $Z^n$.
For fixed $y$, the posterior probability of $x$ is therefore the probability of the noise word $x\oplus y$.
Choose $\delta>0$ and $0<\alpha<1/2$ so that
$R+h_2(\alpha)<h_2(q)-\delta$.
Except on a set of noise probability $o(1)$, every realized noise word has probability at most
$2^{-n(h_2(q)-\delta)}$ by the law of large numbers applied to its self-information.
There are at most $2^{nh_2(\alpha)}$ error sets of size at most $\alpha n$.
Indeed, under a product Bernoulli$(\alpha)$ law each such set has probability at least $2^{-nh_2(\alpha)}$.
Consequently
\begin{equation}\label{eq:genie-count}
 \Pq\{\text{at most }\alpha n\text{ predictor errors}\}
 \le o(1)+2^{n(R+h_2(\alpha)-h_2(q)+\delta)}=o(1).
\end{equation}
The count does not depend on the side word or on the lookahead.

Mark $i$ if $e_i(H_i)\ge\tau$.
The expected number of predictor errors outside the marks is at most $n\tau$ under $\Pq$.
The probability of more than $\alpha n/2$ such errors is at most $2\tau/\alpha$.
Set $\gamma=\alpha/2$ and choose $\tau>0$ small enough that $2\tau/\alpha<\eps/2$.
If there are fewer than $\lfloor\gamma n\rfloor$ marks, either the predictor makes at most $\alpha n$ errors in total or more than $\alpha n/2$ errors outside the marks.
Equation~\eqref{eq:genie-count} proves the bound under $\Pq$.
The marks use only the source, which has the same law under $\Pp$.
\end{proof}

\begin{lemma}[Changing only the current window]\label{lem:change}
For every fixed $\tau,\eta>0$ and all sufficiently large $L=d+1$, at each marked position with $i+d\le n$,
\[
 \Pp\{\widehat X_i\ne X_i\mid\F_i\}
 \ge \frac{\tau}{2}\exp\{-L(\D{q}{p}+\eta)\}.
\]
\end{lemma}
\begin{proof}
Fix a marked history.
With $M$ and $Y^{i-1}$ fixed, the decoder's decision at $i$ is a function of $Y_i,\ldots,Y_{i+d}$.
Under the test channel its conditional error is at least $\tau$.
Indeed the conditional law of the remaining source given $\F_i$ is the law given $H_i$, and the predictor used for the mark minimizes error under that law and the test noise.
Only the next $L$ noise bits need be changed to compare the two error probabilities.

Write $Q^L$ and $P^L$ for the product noise laws of parameters $q$ and $p$.
The log likelihood ratio $\ln(Q^L(Z)/P^L(Z))$ under $Q^L$ is a sum of $L$ independent terms of mean $\D{q}{p}$.
The probability that the sum exceeds $L(\D{q}{p}+\eta)$ is at most $\tau/2$ for all sufficiently large $L$, uniformly over the chosen history.
Delete that exceptional set from the conditional error event under the test channel.
The remaining probability is at least $\tau/2$ and on it the density of the true noise relative to the test noise is at least $\exp\{-L(\D{q}{p}+\eta)\}$.
The conditional source law cancels in this comparison.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:converses}\,\ref{it:test}]
Choose $\eta>0$ so that $c(\D{q}{p}+\eta)<1$.
Use the marks of Lemma~\ref{lem:genie} and drop the last $d$ positions, whose windows might be short.
For large $n$ this leaves at least $\gamma n/2$ marks with probability at least $1-\eps$.
By Lemma~\ref{lem:change} we can take $u_L=(\tau/2)\exp\{-L(\D{q}{p}+\eta)\}$.
Since $L=c\ln n+O(1)$, the product $ku_L$ in \eqref{eq:survival} is bounded below by a positive constant times
\[
 \frac{n^{1-c(\D{q}{p}+\eta)}}{\ln n}.
\]
This diverges, and $\eps$ is arbitrary.
\end{proof}

\section{Why the limiting coefficient doubles}\label{sec:distance}

A test channel that makes a bit hard to guess can lose too much probability when we return to the true channel.
Near rate one we test a short block instead.
At each block boundary we list the labels whose conditional probability given the description and the true past exceeds a fixed threshold.
At many boundaries substantial probability remains outside the list.
Two independent draws from the posterior restricted to the unlisted labels usually have different block labels.
Their mean Hamming distance over the observed window is at most half its length.
The resulting ambiguity under the \emph{true} channel gives the exponent $a/2$.

\subsection{Confusing two continuations}

For binary words $u,v$ of length $L$, let $K_u,K_v$ be the laws of their noisy copies and let $m=d_H(u,v)$ be their Hamming distance.
The coordinates where they agree factor out of
$\sum_y\min\{K_u(y),K_v(y)\}$.
On the remaining $m$ coordinates keep just the outputs at distance $\lfloor m/2\rfloor$ from $u$.
This gives
\begin{align}
 \sum_y\min\{K_u(y),K_v(y)\}
 &\ge \binom m{\lfloor m/2\rfloor}
       p^{\lceil m/2\rceil}(1-p)^{\lfloor m/2\rfloor}
 \notag\\
 &\ge \frac{\sqrt{p/(1-p)}}{m+1}\,b^m .\label{eq:overlap}
\end{align}
The last inequality uses the largest of $m+1$ binomial coefficients and the smaller of the two parity factors $1$ and $\sqrt{p/(1-p)}$.

\begin{lemma}[A decoder with many possible labels]\label{lem:weighted}
Let $U$ have any distribution on binary words of length $L$.
Let $T(U)$ be a label, each possible label having probability at most $\lambda$.
For any rule estimating this label from the noisy copy of $U$, and any $r>0$, its error probability $P_e$ satisfies
\[
 2P_e\ge \frac{\sqrt{p/(1-p)}\, b^r}{L+1}
       \left(1-\lambda-\frac{L}{2r}\right).
\]
\end{lemma}
\begin{proof}
Let $V$ be an independent copy of $U$.
If the $j$th coordinate has probability $\pi_j$ of being one, the two draws disagree there with probability $2\pi_j(1-\pi_j)\le1/2$.
This is the average-distance argument of the Plotkin bound \cite{plotkin1960} with arbitrary probability weights.
For the role of this counting argument in the zero-rate channel converse, see Bondaschi and Dalai \cite[\S\,IV]{bondaschi2022}.
Hence $\E d_H(U,V)\le L/2$.
The probability of equal labels is at most $\lambda$, so
\[
 \Pr\{T(U)\ne T(V),\ d_H(U,V)\le r\}\ge 1-\lambda-L/(2r).
\]
For fixed $u,v$ with different labels, a decoder faced with the same output $y$ must err on at least one label.
The sum of its two conditional error probabilities is at least the left side of \eqref{eq:overlap}.
On the indicated event this is at least $\sqrt{p/(1-p)}\,b^r/(L+1)$.
Averaging proves the claim.
\end{proof}

\subsection{How often the message leaves many choices}

Partition the source into $N=\lfloor n/s\rfloor$ consecutive blocks of $s$ bits and a remainder of length $\ell=n-sN$.
At each block start $i$ use the conditional law given $H_i=(M,X^{i-1})$.
The block label is the next $s$ source bits.
For an integer $K\ge1$, list the labels whose conditional probability is \emph{strictly greater} than $1/K$.
The list has at most $K$ entries and may depend on the prefix.
Mark the start if the mass outside the list is at least $\tau$.

\begin{lemma}[Counting the marks]\label{lem:lists}
Let $s\ge1$, $N\ge1$, $1\le K\le2^s$, $0<\tau\le1$, $u>0$, and $|\M_n|\le2^{nR}$.
The probability of at most $uN$ marked blocks is at most
\[
 \frac{\tau}{u}+
 2^{\,nR+N+N\log_2 K+2usN+\ell-n+2s}.
\]
\end{lemma}
\begin{proof}
Put $k=\lfloor uN\rfloor+1$.
At an unmarked start the conditional probability of missing the list is less than $\tau$.
By Markov's inequality the chance of at least $k$ unmarked misses is at most $\tau N/k\le \tau/u$.
Outside this event a word with fewer than $k$ marked blocks has fewer than $2k$ misses in total.

For each message specify the set of misses.
There are at most $2^N$ choices of this set.
Proceed through the word in order.
At a listed block there are at most $K$ choices, because all previous blocks are now known.
At a miss allow all $2^s$ labels.
The remainder has $2^\ell$ choices.
Thus at most
$2^{nR+N}K^N2^{2ks+\ell}$
words satisfy the count bounds.
Divide by $2^n$ and use $2ks\le 2usN+2s$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:converses}\,\ref{it:geometry}]
Choose $\theta>0$ with $ca(1/2+\theta)<1$ and put
\[
 u=\frac{1-R}{4},\qquad
 \kappa=\frac12\left(1-\frac1{1+2\theta}\right).
\]
Fix $0<\tau<\min\{1,u\eps\}$, then take $K$ so large that $1/(K\tau)\le\kappa$.
For any prescribed list length $j$, we can also require $K\ge 2j/\tau$.
Finally fix $s$ large enough that $2^s\ge K$ and $1+\log_2 K\le us$.
The exponent in Lemma~\ref{lem:lists} is at most $-usN+R\ell+2s$, which tends to $-\infty$.
Hence more than $uN$ starts are marked except on a set of probability at most $\eps+o(1)$.
At a marked start each label outside the threshold list has conditional probability at most $1/K$, so every list of $j$ labels misses conditional mass at least $\tau-j/K\ge\tau/2$.

The test at a start asks whether \emph{all} decisions for this block are correct.
Its length is $L=s+d$.
The last decision has seen at most $L$ side bits from the start, so with the past fixed we may regard the full set of decisions as one rule on this noisy window.
Discarding starts whose windows extend past the end loses at most $L-1$ marks.
There are still at least $un/(2s)$ marks for large $n$ on the event just obtained.

Fix the full history $\F_i$ at any remaining mark.
Restrict the conditional source law to labels outside the list and renormalize.
This retains probability at least $\tau$.
Every block label now has probability at most $1/(K\tau)$, and the future noise remains independent.
Apply Lemma~\ref{lem:weighted} with $r=(1/2+\theta)L$ and the label equal to the first $s$ bits of the window.
Returning to the original conditional law gives a lower bound $u_L$ on the probability of a wrong decision in the block, with
\begin{equation}\label{eq:block-risk}
 u_L=\frac{\tau\kappa\sqrt{p/(1-p)}}{2(L+1)}\,
       b^{(1/2+\theta)L}.
\end{equation}
For $k$ in \eqref{eq:survival} with $\beta=u/(2s)$, $ku_L$ is bounded below by a positive constant times
\[
 \frac{n^{1-ca(1/2+\theta)}}{(\ln n)^2}.
\]
This tends to infinity.
The bound holds separately at every sufficiently large length satisfying the rate and delay caps.
It therefore gives the same conclusion on any subsequence of such lengths.
Letting $\eps$ tend to zero finishes the proof.
\end{proof}

\section{Attainable coefficients}\label{sec:codes}

We give the block construction and its error estimates to specify the rounding and the behavior at equality.
The exponent arguments are special cases of the Slepian--Wolf and channel coding bounds in
\cite{gallager1979,csiszar1981graph,csiszar2011,gallager1968}.
For general sources, Kelly and Wagner \cite{kelly2011} exploit zeros of the side information channel, whereas our binary channel has full support.
Dabirnia, Joudeh and Guill\'en i F\`abregas \cite{dabirnia2026} give a direct treatment of expurgation for source coding with side information.

\subsection{Using a block code at a deadline}

\begin{lemma}[Block construction of Weissman and El Gamal {\cite[Theorem~7]{weissman2006}}]\label{lem:chunks}
Suppose length-$L$ codes with the whole side word available have rates $r_L$ with $\limsup_{L\to\infty}r_L\le R$ and, for all sufficiently large $L$, error probability at most
$B(L+1)^j e^{-LE}$ with $B\ge0$, $j$ a nonnegative integer and $E>0$.
Then every $c>1/E$ is attainable at rate $R$.
If $j=0$, so is $c=1/E$.
\end{lemma}
\begin{proof}
Take $d_n=L=\lceil c\ln(n+1)\rceil$.
Split $X^n$ into $\lfloor n/L\rfloor$ complete blocks and a remainder.
Send the descriptions of all complete blocks and the remainder verbatim in one message.
The first decision in a complete block can already use every side observation in that block.
The rate is at most the block rate plus $L/n$.
A union bound over the complete blocks gives a vanishing error bound both for $cE>1$ and for $cE=1$ with $j=0$, since for large $n$
\[
 1-\Psuccess(n)\le\frac{n}{L}\,B(L+1)^j(n+1)^{-cE}
 =O\bigl(n^{1-cE}(\ln n)^{j-1}\bigr).\qedhere
\]
\end{proof}

With $j>0$, equality in the coefficient can still be obtained when the exponent grows strictly with the rate \cite[remarks after Theorem~7]{weissman2006}.
Suppose the bound of Lemma~\ref{lem:chunks} holds with exponent $E(R)>0$ and also at rates $R_k\downarrow R$ with $E(R_k)>E(R)$.
Use the same $c=1/E(R)$ and the same integer delays in each of the constructions at rate $R_k$.
Choose strictly increasing lengths $n_k$ so that, for all $n\ge n_k$, construction $k$ has rate at most $R_k+1/k$ and error at most $1/k$.
Use construction $k$ for $n_k\le n<n_{k+1}$.
At the finitely many smaller lengths one can send the source.
The resulting sequence satisfies \eqref{eq:attain}.

\subsection{Random binary syndromes}

Let $h_2(p)<R<1$, $L\ge1$ and $m=\lceil LR\rceil$.
Use a binary $m\times L$ matrix $A$ and send the syndrome $AX^L$, with arithmetic over the two-element field.
The message alphabet consists of all $m$-bit words.
On unused messages outside the image of $A$, the decoder returns $0^L$.
On receiving $AX^L$, it adds $AY^L$ to obtain $AZ^L$.
It chooses a word $\widehat Z$ of minimum Hamming weight with this syndrome, breaking ties deterministically, and returns $Y^L\oplus\widehat Z$.
The error event is exactly $\{\widehat Z\ne Z^L\}$.

This is Wyner's reduction \cite[\S\,VI-C]{wyner1974}.
See also Chen et al.\ \cite{chen2009} and Wang and Kim \cite{wang2015} on the duality for linear codes.
K\"orner and Marton \cite{korner1979} use the related operation of adding two transmitted syndromes to reconstruct a modulo-two sum.
Here the decoder computes one of the syndromes locally.
The following binary calculation uses the linear random-coding method of Csisz\'ar \cite{csiszar1982}.

\begin{lemma}[Random-coding bound]\label{lem:syndrome}
For every $L$ there is a matrix $A$ for which the block error probability is at most
$(L+1)^2\exp\{-L\rc(R)\}$.
\end{lemma}
\begin{proof}
Choose $A$ with independent fair entries.
For each distinct pair $z,z'$ the probability over $A$ of equal syndromes is $2^{-m}$, since the inner product of a fair row with $z\oplus z'\ne0$ is fair.
For a noise word $z$ of weight $Lv$ with $v\le1/2$, at most $(L+1)e^{Lh(v)}$ words have weight at most $Lv$.
Indeed $\binom{L}{i}\le e^{Lh(i/L)}$ by bounding a single binomial probability by one, and $h$ increases on $[0,1/2]$.
A union bound over competing words, capped at one, gives conditional error probability over $A$ of at most
\[
 (L+1)\exp\{-L[R\ln2-h(v)]_+\},\qquad [u]_+=\max\{0,u\}.
\]
The probability that the noise has weight $Lv$ is at most $e^{-L\D{v}{p}}$ by the same binomial estimate.
Thus the expected error over matrices is at most $(L+1)^2 e^{-LE}$, where
\begin{equation}\label{eq:minimum}
 E=\min_{0\le v\le1}\left\{\D{v}{p}+[R\ln2-h(v)]_+\right\}.
\end{equation}
In this sum the classes with $v>1/2$ require only the trivial error bound one, since $\D{v}{p}\ge\D{1/2}{p}\ge E$.
At least one matrix meets the expected bound.

To evaluate \eqref{eq:minimum}, on $[q_R,1]$ the divergence is increasing and the value at $q_R$ is $\D{q_R}{p}$.
On $[0,q_R]$ the objective is
\begin{equation}\label{eq:tilt}
 2\D{v}{t}+R\ln2-\ln(1+b),
\end{equation}
as follows by expanding $\D{v}{p}-h(v)$ and using $(\sqrt p+\sqrt{1-p})^2=1+b$.
It is minimized at $\min\{t,q_R\}$.
At $R=\crit$ we have $\D{t}{p}=\crit\ln2-\ln(1+b)$, giving \eqref{eq:random}.
\end{proof}

The exponent $\rc(R)$ is positive and strictly increasing on $(h_2(p),1)$.
On the first branch this follows from strict increase of $q_R$ and of $\D{q}{p}$ for $q>p$.
On the second branch its slope is $\ln2$.
Since the block rate is $m/L\le R+1/L$, the construction following Lemma~\ref{lem:chunks} attains $1/\rc(R)$ for every rate in this open interval.

\subsection{The expurgated branch}

At high source rates the kernel of $A$ can be small.
Instead of counting all noise words that might beat the true noise, we sum over nonzero differences in that kernel.
We use Gallager's expurgated bound \cite{gallager1965,gallager1968} in a form for linear codes.
For the corresponding asymptotic exponent of typical binary linear codes see Barg and Forney \cite[Theorem~3.2]{barg2002}, with channel rate $1-R$.

\begin{lemma}[Expurgated bound]\label{lem:expurgated}
For each $\rho\ge1$ and each $L$ there is a matrix $A$ for which the block error probability is at most $\exp\{-L\ex(R,\rho)\}$, where
\[
 \ex(R,\rho)=\rho\left[R\ln2-\ln(1+b^{1/\rho})\right].
\]
If $\xrate<R<1$, the maximum over $\rho\ge1$ is $a q_R$ and is strictly greater than $\rc(R)$.
\end{lemma}
\begin{proof}
An error for a fixed matrix requires some nonzero $v\in\ker A$ with $\wt(Z^L\oplus v)\le\wt(Z^L)$.
Write $P$ for the noise law on this block.
For each fixed difference $v$, the weight comparison implies $P(Z^L\oplus v)\ge P(Z^L)$, since $p<1/2$.
Its probability is at most the Bhattacharyya coefficient
\[
 \sum_z\sqrt{P(z)P(z\oplus v)}=b^{\wt(v)}.
\]
The equality follows by multiplying the contributions of the coordinates.
A union bound and subadditivity of $x^{1/\rho}$ on nonnegative reals give
\[
 P_e(A)^{1/\rho}\le \sum_{v\in\ker A\setminus\{0\}} b^{\wt(v)/\rho}.
\]
Each nonzero $v$ belongs to the kernel of a fair random matrix with probability $2^{-m}$.
The expected right side is at most $2^{-m}(1+b^{1/\rho})^L$ by the binomial theorem.
Choosing a matrix meeting this upper bound and raising to the power $\rho$ proves the finite estimate.

For the optimization put $v_\rho=b^{1/\rho}/(1+b^{1/\rho})$.
Since $h(q_R)=R\ln2$, direct substitution gives
\[
 \ex(R,\rho)=a q_R-\rho\D{q_R}{v_\rho}.
\]
At $\rho=1$ we have $v_1=w$ and $\ex(R,1)=\rc(R)$ for $R\ge\crit$.
If $R>\xrate$, then $w<q_R<1/2$.
Taking $\rho=\ln b/\ln(q_R/(1-q_R))>1$ makes $v_\rho=q_R$.
The divergence vanishes there and is strictly positive at $\rho=1$.
\end{proof}

\subsection{Proofs of the coefficient statements}

\begin{proof}[Proof of Theorem~\ref{thm:cost}]
For an attainable $c<1/\D{q_R}{p}$ choose $c'>c$ with $c'\D{q_R}{p}<1$.
By continuity choose $q$ slightly above $q_R$ with $q<1/2$ and $c'\D{q}{p}<1$.
There is a rate cap $R'$ strictly between $R$ and $h_2(q)$.
Eventually $r_n\le R'$ and $d_n\le c'\ln n$, contradicting Theorem~\ref{thm:converses}\,\ref{it:test}.
Similarly if $c<2/a$ we can enlarge $c$ and $R$ slightly while keeping $c'a<2$ and $R'<1$, contradicting Theorem~\ref{thm:converses}\,\ref{it:geometry}.
Both lower bounds therefore hold for the infimum.

We have already shown attainability of $1/\rc(R)$.
Above $\xrate$, Lemma~\ref{lem:expurgated} and the constant-prefactor case of Lemma~\ref{lem:chunks} attain $1/(a q_R)$.
This proves \eqref{eq:bracket} and the minimum through $\crit$.

For the inverse statement, fix $p<q\le t$.
If a lower rate admitted coefficient $1/\D{q}{p}$ then so would some rate $R'$ strictly between $h_2(p)$ and $h_2(q)$, since increasing the rate cap preserves the same codes.
This contradicts $C_p(R')=1/\D{q_{R'}}{p}>1/\D{q}{p}$.
The construction above uses the specific schedule $\lceil\ln(n+1)/\D{q}{p}\rceil$ throughout this interval.

As $R\uparrow1$, $q_R\uparrow1/2$, so the expurgated bound $1/(a q_R)$ tends to $2/a$, matching the second converse.
At rate one we may send $X^n$ and ignore the side observations, taking $d_n=1$ in \eqref{eq:attain}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transition}]
For $R\ge\crit$, evaluating \eqref{eq:tilt} at $v=q_R$ gives
\begin{equation}\label{eq:gap}
 \D{q_R}{p}-\rc(R)=2\D{q_R}{t}.
\end{equation}
Both exponents on the left are at least $D_*$.
By attainability of $1/\rc(R)$ and the first converse bound,
\[
 0\le\frac1{\rc(R)}-C_p(R)
 \le\frac{2\D{q_R}{t}}{D_*^2}.
\]
Using $\ln x\le x-1$ in the two terms of the divergence yields
$\D{q_R}{t}\le(q_R-t)^2/[t(1-t)]$.
Concavity of $h_2$ on $[t,1/2]$ places it above its chord, giving
\[
 q_R-t\le (1/2-t)\frac{R-\crit}{1-\crit}.
\]
Together these inequalities prove \eqref{eq:quadratic}.
\end{proof}

\section{Fixed rates above the critical rate}\label{sec:interval}

There is a useful comparison with ordinary channel coding without feedback.
For a binary symmetric channel the reliability exponent in nats tends to $a/2$ as the channel rate decreases to zero through positive rates \cite{berlekamp1964,shannon1967a,shannon1967b,burnashev2015}.
For ordinary Slepian--Wolf blocks, Mergen \cite{mergen2026} studies high-rate error exponents, including the limit with the entire side word available.
The same constant appears in the converse here for a concrete reason.
Fix a source rate below one and a list length.
For a sufficiently large block size, the encoder leaves many histories where every list of that length misses substantial probability.
At each such history the average-distance argument forces the decoder to distinguish between different labels at distance at most slightly more than half the observation length.
Increasing the number of bits per tested block allows longer lists while adding only a constant to the observation length.

Knowing the ordinary reliability function at the complementary rate $1-R$ does not by itself determine the delay coefficient.
For source rates $R$ just above $\crit$, the channel rate $1-R$ lies just below its critical value.
The channel exponent there equals $R\ln 2-\ln(1+b)$ by Burnashev \cite[Theorem~1(1), (15) and (18)]{burnashev2015}, after converting to nats.
On a sufficiently short interval above $\crit$, this equals $\rc(R)$ and is strictly below $a/2$.
Indeed, at $\xrate$ the value is $aw<a/2$, by the calculation in Lemma~\ref{lem:expurgated}.
The two converse bounds in \eqref{eq:bracket} are both strictly below $1/\rc(R)$ there, the first by \eqref{eq:gap}.
So the gap persists even where the corresponding block exponent is known.

The issue is the allocation of information across the word.
A block construction fixes boundaries and waits until the end of each block to begin decoding it.
A general encoder may link decisions across many boundaries.
Can this freedom reduce $C_p(R)$ below $1/\rc(R)$ at any rate in that interval?

\Needspace{19\baselineskip}
\subsection*{Scope of the formal proofs}

The Lean~4 proofs use the probability of recovering the entire word.
Each decision uses the message and the noisy prefix through its
deadline. The rate bound in~\eqref{eq:attain} must hold eventually
for every positive slack. The proofs establish the bounds, exact first
branch and endpoint behavior in Theorem~\ref{thm:cost}, the least rate
on the first branch for a given delay coefficient, both strong converses
in Theorem~\ref{thm:converses} and the quadratic estimate and right
derivative in Theorem~\ref{thm:transition}. For $R\le h_2(p)$ the
test-channel converse excludes every finite coefficient, which gives
$C_p(R)=+\infty$ by convention.

The finite syndrome estimates and the optimization of their exponents
are also formalized. In the test-channel argument the formal estimate
for the number of marked positions takes the delay schedule as given.
The proof in the text shows that the constants can be chosen independently
of that schedule. The particular integer rounding in the block
construction, the numerical illustration and the comparison with
published channel exponents are given in the text.

\subsection*{Use of AI}
Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon contributed to mathematical development, Lean formalization, numerical checks, literature review and writing under the author's direction.

\end{document}